\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,hmargin=0.97in,top=0.89in,bottom=0.93in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\W}{\mathcal W}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\pind}{\operatorname{pind}}

\hypersetup{pdftitle={A cut criterion for total weight choosability},
 pdfauthor={Kecai Deng},pdfsubject={Graph polynomials and list weightings}}
\theoremstyle{definition}
\newtheorem{conjecture}{Conjecture}

\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\begin{center}
{\LARGE A cut criterion for total weight choosability\par}
\medskip
{\large Kecai Deng\par}
\smallskip
{\small School of Mathematical Sciences, Huaqiao University\\
Quanzhou 362000, Fujian, P. R. China\par}
{\small\ttfamily\href{mailto:kecaideng@126.com}{kecaideng@126.com}\par}
\end{center}

\begin{abstract}
We give a necessary and sufficient condition for expressing the graph
polynomial as a linear combination of products of vertex and edge forms
with prescribed multiplicity bounds. The condition consists of cut
inequalities on induced subgraphs and implies total weight choosability
from real lists. Every graph with least adjacency eigenvalue at least $-2$ is
$(2,2)$-choosable, and its total weight matrix has permanent index one
if the graph has an edge. This includes all line graphs of simple graphs.
We introduce absolute total weight choosability and prove absolute
$(2,3)$-choosability under the same spectral hypothesis. Graphs without
isolated edges are absolutely $(1,5)$-choosable, and those with
$\delta(G)\ge 3|V(G)|/4$ are absolutely $(1,4)$-choosable. For fixed
signatures, this lowers the bound of Bensmail et al.\ for abs-proper
labellings from nine labels to five in general and to four under the
degree condition.
\end{abstract}

\begin{center}\begin{minipage}{0.9\linewidth}\small
\textit{Keywords.} Total weight choosability, cut criterion, line graph,
least eigenvalue, signed graph.\\
\textit{2020 Mathematics Subject Classification.} Primary 05C15. Secondary 05C31, 05C50, 05C78.
\end{minipage}\end{center}

\section{Introduction}\label{sec:intro}
All graphs in this paper are finite, simple and undirected.
Let $G=(V,E)$ be a graph with $n$ vertices and $m$ edges. For $v\in V$,
let $E(v)$ denote the set of edges incident with $v$.

An \emph{edge weighting} assigns a real number to each edge of $G$.
A \emph{total weighting} assigns a real number to each vertex and each
edge.
For either weighting $w$, the \emph{weighted degree} of $v$ is
\[
 \sigma_w(v)=w(v)+\sum_{e\in E(v)}w(e),
\]
where $w(v)=0$ for an edge weighting. We call $w$ \emph{proper} if
$\sigma_w(u)\ne\sigma_w(v)$ for every $uv\in E$.

No edge weighting distinguishes the ends of an isolated edge (a $K_2$ component).
In 2004, Karo\'nski, {\L}uczak and Thomason~\cite{KLT04} conjectured
that every graph without isolated edges admits a proper edge weighting
with weights in $\{1,2,3\}$. Kalkowski, Karo\'nski and Pfender~\cite{KKP10}
showed that five weights suffice. Keusch~\cite{Keusch24} proved the $1$--$2$--$3$ conjecture.

For total weightings the $1$--$2$ conjecture of Przyby{\l}o and
Wo\'zniak~\cite{PW10} asserts that every graph admits a proper total
weighting with weights in $\{1,2\}$.

In the list version, each $z\in V\cup E$ is assigned a set $L(z)$ of real
numbers. We say that $G$ is \emph{$(k,\ell)$-choosable} if every such
assignment with $|L(v)|=k$ for $v\in V$ and $|L(e)|=\ell$ for $e\in E$
admits a proper total weighting $w$ with $w(z)\in L(z)$ for all $z\in V\cup E$.

Bartnicki, Grytczuk and Niwczyk~\cite{BGN09} asked whether the three
weights in the $1$--$2$--$3$ conjecture could be replaced by an arbitrary
list of three real numbers at each edge. Wong and Zhu~\cite{WZ11}
further allowed arbitrary prescribed vertex weights and conjectured that
every graph without isolated edges is $(1,3)$-choosable. Cao~\cite{Cao21}
proved $(1,17)$-choosability and Zhu~\cite{Zhu22} improved this to $(1,5)$.
Recent work on permanents and graph weightings~\mbox{\cite{Claude26,Davis26,KK26,WY26}}
settles the $(1,3)$ conjecture.

Wong and Zhu~\cite{WZ11} and Przyby{\l}o and Wo\'zniak~\cite{PW11}
independently proposed the list version of the $1$--$2$ conjecture,
namely that every graph is $(2,2)$-choosable. Wong and Zhu~\cite{WZ16}
proved that every graph is $(2,3)$-choosable.

Deng and Qiu~\cite{DQ25} proved that every graph admits a proper total
weighting with weights in $\{0,1\}$. Adding one to each weight increases
the sum at $v$ by $d_G(v)+1$, proving the $1$--$2$ conjecture for
regular graphs. They later proved \emph{uniform-span $(2,2)$-choosability}
for all graphs~\cite{DQ27}. Here $L(z)=\{c_z,c_z+h\}$ with arbitrary
$c_z$ and a common $h>0$. Taking $c_z=h=1$ settles the $1$--$2$ conjecture.
In the $(2,2)$ conjecture the span may vary with $z$.

If negative weights are allowed, adjacent weighted degrees can be
distinct and yet have equal absolute value. Meyer~\cite[Section~3]{Meyer23}
and Bensmail, Hocquard, Marcille and Meyer~\cite{BHMM25} studied this
problem for signed graphs. Given a signature
$\varepsilon\colon E\to\{-1,1\}$, a $k$-labelling is a map
$\varphi\colon E\to\{1,\ldots,k\}$. It is \emph{abs-proper} if the absolute
values of the signed sums
$s_{\varepsilon,\varphi}(v)=\sum_{e\in E(v)}\varepsilon(e)\varphi(e)$
are distinct at adjacent vertices.

Bensmail et al.~\cite[p.~23]{BHMM25} suggested studying list and total
variants for signed graphs. We extend the absolute value condition to
arbitrary real lists. A graph $G$ is \emph{absolutely $(k,\ell)$-choosable}
if every assignment of $k$-element vertex lists and $\ell$-element edge
lists admits a total weighting $w$ from the lists with
$|\sigma_w(u)|\ne|\sigma_w(v)|$ on each edge $uv$. For $(1,4)$ the
vertex weights are prescribed arbitrarily and the edge lists need
neither coincide nor be symmetric about zero.

Fix an orientation of $G$ and let
$Q_G(x)=\prod_{u\to v}(x_u-x_v)$ be its graph polynomial.
A total weighting $w$ is proper precisely when $Q_G$ is nonzero at
$x_v=\sigma_w(v)$ for $v\in V$. Using the inner product method of
Cao~\cite{Cao21}, Lu and Zhu~\cite[Lemma~7]{LZ22} showed that
$(1,\ell)$-choosability follows if $Q_G$ can be written as a linear
combination of products of edge forms $x_u+x_v$, each used at most
$\ell-1$ times in each product.

We allow vertex forms $x_v$ as well and determine exactly when
such a representation exists. For nonnegative integer vectors $a=(a_v)_{v\in V}$
and $b=(b_e)_{e\in E}$, let $\W_{a,b}(G)$ be the real span of the products
of $m$ such forms in which each $x_v$ occurs as a factor at most $a_v$
times and each $x_u+x_v$ at most $b_{uv}$ times. We call these bounds
\emph{capacities} and use a scalar for a constant vector.

For $S\subseteq V$ put $E(S)=E(G[S])$, $e(S)=|E(S)|$ and
$a(S)=\sum_{v\in S}a_v$. Let $\partial S$ consist of the edges with
exactly one end in $S$. For disjoint sets $A,B\subseteq V$, either
possibly empty, let $e(A,B)$ count the edges joining them.

Put $S=A\cup B$. Add $t$ to the variables indexed by $A$ and subtract
$t$ from those indexed by $B$. On an edge joining $A$ to $B$ the
difference $x_u-x_v$ changes but the sum $x_u+x_v$ does not. On an
edge within either part the reverse holds. Both change on an edge of
$\partial S$. Thus $Q_G$ has degree $e(A,B)+|\partial S|$ in $t$.
If $Q_G\in\W_{a,b}(G)$, this degree cannot exceed the total capacity
of the forms that change. We prove that the resulting inequalities
also suffice for $Q_G\in\W_{a,b}(G)$.

\begin{theorem}[Cut criterion]\label{thm:cut-main}
We have $Q_G\in\W_{a,b}(G)$ if and only if for every pair of disjoint
sets $A,B\subseteq V$ with $S=A\cup B$,
\begin{equation}\label{eq:general-cut}
 e(A,B)\le a(S)+\sum_{e\in E(A)\cup E(B)}b_e
               +\sum_{e\in\partial S}(b_e-1).
\end{equation}
If~\eqref{eq:general-cut} holds for all such pairs, then any assignment
of real lists of size $a_v+1$ to each vertex $v$ and $b_e+1$ to each
edge $e$ admits a proper total weighting from the lists.
\end{theorem}

To recover the representation from the cut inequalities, we delete
one form and restrict the others to its kernel. The directions
$\one_A-\one_B$ suffice throughout the induction. The representation
yields a nonzero coefficient within the prescribed bounds. As $K_{2,3}$
shows, the existence of such a coefficient does not imply the cut
inequalities (Section~\ref{sec:proof}).

For $a=b=1$ the boundary term vanishes and~\eqref{eq:general-cut} becomes
\begin{equation}\label{eq:two}
 2e(A,B)\le |S|+e(S).
\end{equation}
For graphs satisfying~\eqref{eq:two} we obtain the algebraic strengthening
of $(2,2)$-choosability proposed by Wong and Zhu~\cite{WZ11,WZ17}. The total weight matrix $\mathsf A_G$
is the coefficient matrix of $\sigma_w(u)-\sigma_w(v)$, $u\to v$, in the
variables $w(z)$, $z\in V\cup E$. For $m>0$, $\pind(\mathsf A_G)=1$ means
that some $m$ columns with distinct indices form a matrix with nonzero permanent.

Wu, Luo and Gao~\cite[Corollary~4.2 of the preprint]{WLG25} proved
$(2,2)$-choosability for line graphs of trees. We extend their result
to line graphs of arbitrary simple graphs.
\begin{theorem}\label{thm:line}
Let $G$ be the line graph of a simple graph. Then $G$ is
$(2,2)$-choosable. If $G$ has an edge, then $\pind(\mathsf A_G)=1$.
\end{theorem}
For line graphs, the difference $|S|+e(S)-2e(A,B)$ is a sum of squares.
Writing this sum as a quadratic form gives a spectral criterion.
\begin{theorem}\label{thm:spectral-main}
Let $G$ be a graph with least adjacency eigenvalue at least $-2$.
Then $G$ is $(2,2)$-choosable. If $G$ has an edge, then $\pind(\mathsf A_G)=1$.
This applies in particular to generalized line graphs.
\end{theorem}
To distinguish absolute values we replace $x_u-x_v$ by
$x_u^2-x_v^2$. The extra factor $x_u+x_v$ is precisely the edge form
already used in the representation. Thus one additional choice per
edge suffices under the same cut inequalities.
\begin{theorem}\label{thm:23}
Every graph with least adjacency eigenvalue at least $-2$ is absolutely
$(2,3)$-choosable. The same holds for every block graph.
\end{theorem}
\begin{theorem}\label{thm:14}
Every graph of order $n$ with $\delta(G)\ge3n/4$ is absolutely $(1,4)$-choosable.
\end{theorem}
A separate application of the weighted permanent theorem gives a general bound.
\begin{proposition}\label{prop:15}
Every graph without isolated edges is absolutely $(1,5)$-choosable.
\end{proposition}

For a fixed signature, Bensmail et al.~\cite[Theorems~3.6 and~3.8]{BHMM25}
proved that nine labels suffice to distinguish the absolute values of
adjacent signed sums. For the sums themselves, five suffice. They conjectured that
three suffice even for absolute values~\cite[Conjecture~4.1]{BHMM25}.
Theorem~\ref{thm:14} and Proposition~\ref{prop:15} yield the following corollary.
\begin{corollary}\label{cor:signed}
Let $G$ be a graph without isolated edges. For every signature
$\varepsilon$ of $G$, there is an abs-proper $5$-labelling of
$(G,\varepsilon)$. If $\delta(G)\ge 3n/4$, there is an abs-proper
$4$-labelling of $(G,\varepsilon)$.
\end{corollary}

\section{Proof of the cut criterion}\label{sec:proof}
\subsection{Products of linear forms}
For a list $\mathcal L$ of linear forms, let $\mathcal S(\mathcal L)$
be the real span of the products of its sublists, including the empty
product $1$. Repeated entries are counted separately.
When the forms span the dual space, this is the external polynomial
space of Holtz and Ron~\cite[Section~4]{HR11}. Their characterization
uses the degrees in directions normal to hyperplanes spanned by
members of the list. For the forms in Lemma~\ref{lem:products} such
a normal satisfies equations $\eta_i=0$ or $\eta_i=\pm\eta_j$.
The solution space is one-dimensional, so all nonzero coordinates
have the same absolute value. We give a direct proof for these forms,
including the case in which they do not span.

Write $\deg_\eta f$ for the degree in $t$ of $f(x+t\eta)$ with $x$
left indeterminate, and set $\deg_\eta0=-\infty$. A nonzero linear
form has degree one in this direction if it is nonzero at $\eta$,
and degree zero otherwise. Let $m_{\mathcal L}(\eta)$ count the entries
of $\mathcal L$ that are nonzero at $\eta$. We call $\eta$ \emph{ternary}
if all its coordinates lie in $\{0,1,-1\}$.

\begin{lemma}\label{lem:products}
Suppose each entry of $\mathcal L$ is a nonzero scalar multiple of
$x_i$ or of $x_i\pm x_j$ with $i\ne j$. A real polynomial
$f(x_1,\ldots,x_n)$ belongs to $\mathcal S(\mathcal L)$ if and only if
\[
 \deg_\eta f\le m_{\mathcal L}(\eta)\qquad
     \text{for every }\eta\in\{0,1,-1\}^n.
\]
\end{lemma}
\begin{proof}
The degree of a subproduct in the direction $\eta$ is at most
$m_{\mathcal L}(\eta)$, and this bound is preserved under linear
combinations. For the converse, we use induction on $|\mathcal L|$ for all
$n$ simultaneously, following Ardila and Postnikov~\cite[proofs of
Propositions~4.4 and~4.5(1), $k=0$]{AP10}.
If $\mathcal L$ is empty, the degree bounds in the coordinate
directions force $f$ to be constant.

Delete one entry $L$ from $\mathcal L$ and denote the remaining list
by $\mathcal L^-$. It suffices to write $f=h+Lg$ with
$h,g\in\mathcal S(\mathcal L^-)$. By permuting the variables and
changing their signs, we may assume that $L$ is a multiple of $x_n$
or $x_n-x_{n-1}$. Restrict $f$ and the
entries of $\mathcal L^-$ by setting $x_n=0$ or $x_n=x_{n-1}$,
respectively. Call the results $\bar f$ and $\overline{\mathcal L}$,
discarding all zero restrictions from the list. Its remaining entries
are again of the required form. In particular, identifying the two
variables in $x_n+x_{n-1}$ leaves $2x_{n-1}$.

Extend a ternary vector $\bar\eta$ in $n-1$ coordinates to $\eta$
by appending $0$ or $\bar\eta_{n-1}$, respectively. A retained entry
$M$ has $\bar M(\bar\eta)=M(\eta)$, while the deleted entry $L$ and
all entries with zero restriction vanish at $\eta$. Restricting
$f(x+t\eta)$ cannot increase its degree in $t$, so
\[
 \deg_{\bar\eta}\bar f
 \le\deg_\eta f
 \le m_{\mathcal L}(\eta)
 =m_{\overline{\mathcal L}}(\bar\eta).
\]
By induction, $\bar f$ is a linear combination of subproducts of
$\overline{\mathcal L}$. Replacing each factor by the corresponding
entry of $\mathcal L^-$ gives $h\in\mathcal S(\mathcal L^-)$ with restriction $\bar f$.
Thus $f-h$ vanishes on $L=0$ and is divisible by $L$. Write $f-h=Lg$.

Both $f$ and $h$ satisfy the bounds for $\mathcal L$. If $g\ne0$,
additivity of degree under multiplication gives
\[
 \deg_\eta g
 =\deg_\eta(f-h)-\deg_\eta L
 \le m_{\mathcal L}(\eta)-\deg_\eta L
 =m_{\mathcal L^-}(\eta).
\]
Induction now gives $g\in\mathcal S(\mathcal L^-)$, which also holds
if $g=0$. This proves $f\in\mathcal S(\mathcal L)$.
\end{proof}

\subsection{From products to list weightings}
For $e=uv$ put $\ell_e=x_u+x_v$. Write $X_v=z_v+\sum_{e\ni v}y_e$, with
$z_v$ and $y_e$ the vertex and edge variables. For homogeneous
polynomials $F,R$ of the same degree use the inner product
\[
 \langle F,R\rangle=\sum_\gamma \gamma!\,[x^\gamma]F\,[x^\gamma]R,
 \qquad \gamma!=\prod_i\gamma_i!.
\]
For multi-indices $\alpha$ on $V$ and $k$ on $E$ we use the same
factorial notation and compare indices coordinatewise. Suppose that
$|\alpha|+|k|=d=\deg F$ and put $R=x^\alpha\prod_e\ell_e^{k_e}$. Then
\begin{equation}\label{eq:coefficient}
 \alpha!k!\,[z^\alpha y^k]F(X)=\langle F,R\rangle.
\end{equation}
To see this, expand both sides of
\[
 \Bigl(\sum_v x_vX_v\Bigr)^d
   =\Bigl(\sum_v x_v z_v+\sum_e\ell_e(x)y_e\Bigr)^d.
\]
For $|\gamma|=d$, the coefficients of $x^\gamma z^\alpha y^k$ give
\[
 \frac{d!}{\gamma!}[z^\alpha y^k]X^\gamma
 =\frac{d!}{\alpha!k!}[x^\gamma]R.
\]
Multiplying by $\gamma![x^\gamma]F/d!$ and summing over $\gamma$
gives~\eqref{eq:coefficient}.

\begin{lemma}\label{lem:pairing}
Let $F$ be homogeneous of degree $d$ and let $P$ be a linear
combination of products of $d$ vertex and edge forms with capacities
$a,b$. Suppose that $\langle F,P\rangle\ne0$. Then $[z^\alpha y^k]F(X)\ne0$
for some $\alpha\le a$ and $k\le b$. Moreover, for any polynomial $H(z,y)$ of
degree less than $d$, $F(X)+H(z,y)$ has a nonzero evaluation on any
vertex and edge lists of sizes $a_v+1$ and $b_e+1$, respectively.
\end{lemma}
\begin{proof}
Some product in $P$ has nonzero pairing with $F$. By~\eqref{eq:coefficient}
the corresponding coefficient of $F(X)$ is nonzero. Since the monomial
has degree $d$, adding $H$ leaves its coefficient unchanged. The result
follows from the Combinatorial Nullstellensatz~\cite[Theorem~1.2]{Alon99}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cut-main}]
Form $\mathcal L$ from $a_v$ copies of $x_v$ for each vertex $v$ and
$b_e$ copies of $\ell_e=x_u+x_v$ for each edge $e=uv$.
Write a ternary vector as $\eta=\one_A-\one_B$ for disjoint sets
$A,B$, where $\one_A$ is the indicator of $A$. Put $S=A\cup B$.
A factor $x_u-x_v$ of $Q_G$ contributes one to $\deg_\eta Q_G$ precisely
when its endpoints have different coordinates in $\eta$. For the edge
form, $\ell_e(\eta)\ne0$ if and only if $e$ lies inside $A$ or $B$,
or $e\in\partial S$. Hence
\[
 \deg_\eta Q_G=e(A,B)+|\partial S|,\qquad
 m_{\mathcal L}(\eta)=a(S)+\sum_{e\in E(A)\cup E(B)}b_e
                              +\sum_{e\in\partial S}b_e.
\]
Thus Lemma~\ref{lem:products} identifies~\eqref{eq:general-cut} with
the condition $Q_G\in\mathcal S(\mathcal L)$. Taking the homogeneous
part of degree $m$ retains just the subproducts with $m$ factors.
Since $Q_G$ itself is homogeneous of degree $m$, this proves the
equivalence with $Q_G\in\W_{a,b}(G)$.

Now assume~\eqref{eq:general-cut} holds for all $A,B$.
We may take $F=P=Q_G$ in Lemma~\ref{lem:pairing}, since
$\langle Q_G,Q_G\rangle>0$. Thus $P_G(z,y)=Q_G(X)$ has a nonzero
coefficient within the capacities and hence a nonzero evaluation on the
given lists. At this evaluation every factor $X_u-X_v$ is nonzero,
so the resulting total weighting is proper.
\end{proof}

A nonzero coefficient within the prescribed bounds need not imply
the cut inequalities. For $K_{2,3}$ take $a=b=1$. Its bipartition violates
\eqref{eq:general-cut}, since $6>5$. Yet its total weight matrix has permanent
index one by Wong and Zhu~\cite[Corollary~9]{WZ17}. The coefficient can also be computed directly. Orient the edges from $\{u,v\}$ to $\{1,2,3\}$,
keep $y=y_{u1}$ and set all other edge variables to zero. Taking the
coefficient of $z_i$ in the two factors at each $i$ gives
\[
 [z_1z_2z_3]P_G=-(z_u+z_v-y)(z_u+z_v+y)^2.
\]
Hence $[z_uz_vz_1z_2z_3y]P_G=-2$. For $a=0$, the
bipartition of any bipartite graph with an edge violates
\eqref{eq:general-cut} regardless of the edge capacities.

\section{Line graphs and the least eigenvalue}\label{sec:spectral}
Suppose~\eqref{eq:two} holds for all cuts of all induced subgraphs.
Then $G$ is $(2,2)$-choosable. For $m>0$, the proof of
Theorem~\ref{thm:cut-main} gives a squarefree monomial of degree $m$
with nonzero coefficient in $P_G$. Expanding the $m$ factors of $P_G$
shows that this coefficient is the permanent of the submatrix of
$\mathsf A_G$ on the corresponding columns. Thus $\pind(\mathsf A_G)=1$.

\begin{proof}[Proof of Theorem~\ref{thm:line}]
Let $G=L(H)$. Two vertices of $G$ are adjacent if and only if the
corresponding edges of $H$ share an end. For disjoint sets
$A,B\subseteq E(H)$ put $S=A\cup B$.
Write $d_A(v)$ and $d_B(v)$ for the numbers of edges in $A$ and $B$
incident with $v$. Since $H$ is simple, each pair of adjacent edges
has exactly one common end. Counting pairs at their common end gives
\[
 e(S)=\sum_{v\in V(H)}\binom{d_A(v)+d_B(v)}{2},
 \qquad e(A,B)=\sum_{v\in V(H)}d_A(v)d_B(v).
\]
Using $\sum_v(d_A(v)+d_B(v))=2|S|$ we obtain
\begin{equation}\label{eq:line}
 |S|+e(S)-2e(A,B)=\tfrac12\sum_{v\in V(H)}(d_A(v)-d_B(v))^2\ge0.\qedhere
\end{equation}
\end{proof}

Let $N$ be the unsigned vertex-edge incidence matrix of $H$. For
$\eta=\one_A-\one_B$ the right side of~\eqref{eq:line} is
$\tfrac12\|N\eta\|^2$.
Writing $M_G$ for the adjacency matrix of $G$, we have
$N^{\mathsf T}N=M_{L(H)}+2I$. For any graph $G$ the corresponding
identity, allowing arbitrary vertex capacities, is
\begin{equation}\label{eq:quadratic}
 a(S)+e(A)+e(B)-e(A,B)
   =\tfrac12\eta^{\mathsf T}\bigl(M_G+2\diag(a)\bigr)\eta.
\end{equation}
When $b=1$, inequality~\eqref{eq:general-cut} says precisely that
the expression in~\eqref{eq:quadratic} is nonnegative.
Thus if $M_G+2\diag(a)$ is positive semidefinite, Theorem~\ref{thm:cut-main}
applies to vertex lists of size $a_v+1$ and two-element edge lists.

\begin{proof}[Proof of Theorem~\ref{thm:spectral-main}]
By hypothesis $M_G+2I$ is positive semidefinite. Taking $a=1$
in~\eqref{eq:quadratic} gives~\eqref{eq:two}, and the argument at the start
of this section gives both conclusions.

A generalized line graph~\cite[Definition~1.1.6]{CRS04} is obtained from $L(H)$
by adding at each $v\in V(H)$ a possibly empty clique of even order
with a perfect matching removed, and joining its vertices to those of
$L(H)$ representing edges at $v$. Extend the columns of $N$ by zeros,
adding one coordinate for each deleted matching pair. For a pair at $v$
use columns $\mathbf e_v+\mathbf f$ and $\mathbf e_v-\mathbf f$, where
$\mathbf e_v$ and $\mathbf f$ are the unit vectors for $v$ and for the
new coordinate of the pair. All columns have squared norm two, and two
distinct columns have inner product one if their vertices are adjacent
and zero otherwise. Thus $M_G+2I$ is a Gram matrix.
\end{proof}

\paragraph{Attaching cliques.}
Wu, Luo and Gao~\cite[Theorem~4.3 of the preprint]{WLG25} proved
that attaching a clique at a vertex preserves $(2,2)$-choosability.
It also preserves~\eqref{eq:two}. Let $c$ be the coordinate of
$\eta$ at the shared vertex, and let $r$ of the new coordinates be
nonzero, with sum $s$. For $a=1$ the left side of~\eqref{eq:quadratic} increases by
\[
 r+\tfrac12(s^2-r)+cs\ge\tfrac12(s^2-|s|)\ge0,
\]
since $|c|\le1$, $r\ge|s|$ and $s$ is an integer. Each component of a
block graph can be built from a single vertex by successively attaching
cliques. Thus every block graph satisfies~\eqref{eq:two}, even though its
least eigenvalue can be arbitrarily small. For $t,d\ge1$, the graph formed
by $t$ copies of $K_{d+1}$ sharing one vertex has minimum degree $d$
and contains an induced $K_{1,t}$, so its least eigenvalue is at most
$-\sqrt t$ by interlacing.

\section{Absolute values of weighted degrees}\label{sec:abs}
\begin{proposition}\label{prop:abs}
Let $F_G(x)=\prod_{u\to v}(x_u^2-x_v^2)$. The inequalities
\eqref{eq:general-cut} hold for $a,b$ if and only if $F_G$ is a linear
combination of products of $2m$ vertex and edge forms with capacities
$a,b+\one$. In this case lists of size $a_v+1$ at the vertices and
$b_e+2$ at the edges suffice to distinguish the absolute values of
adjacent weighted degrees.
\end{proposition}
\begin{proof}
Write $D(x)=\prod_{e\in E}\ell_e(x)$. If~\eqref{eq:general-cut} holds,
Theorem~\ref{thm:cut-main} gives a representation of $Q_G$ with
capacities $a,b$. Multiplying by $D$ uses each edge form once more
and gives the required representation of $F_G=Q_GD$.

Conversely, let $\mathcal L$ be the list of forms with capacities
$a,b$ and let $\mathcal L'$ have capacities $a,b+\one$. For every
ternary direction $\eta$,
\[
 \deg_\eta F_G=\deg_\eta Q_G+\deg_\eta D,\qquad
 m_{\mathcal L'}(\eta)=m_{\mathcal L}(\eta)+\deg_\eta D.
\]
Indeed, both increments count the edges $uv$ with $\eta_u+\eta_v\ne0$.
A representation of $F_G$ gives $\deg_\eta F_G\le m_{\mathcal L'}(\eta)$.
Subtracting the common increment gives the bounds for $Q_G$, which
are exactly~\eqref{eq:general-cut}.

Finally, apply Lemma~\ref{lem:pairing} with $F=P=F_G$ and capacities
$a,b+\one$. A nonzero value of $F_G(X)$ means $X_u^2\ne X_v^2$ on
every edge $uv$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:23}]
For both classes, Section~\ref{sec:spectral} gives~\eqref{eq:general-cut}
with $a=b=1$. Apply Proposition~\ref{prop:abs}.
\end{proof}

If $b_e=b$ for every edge $e$, adding $b\,e(A,B)$ to both sides of~\eqref{eq:general-cut} gives
\begin{equation}\label{eq:uniform}
 (b+1)e(A,B)\le a(S)+b\,e(S)+(b-1)|\partial S|.
\end{equation}
\begin{proof}[Proof of Theorem~\ref{thm:14}]
By Proposition~\ref{prop:abs} it suffices to verify~\eqref{eq:uniform} with
$a=0$ and $b=2$. For disjoint $A,B$ and $S=A\cup B$ we have
\[
 3e(A,B)\le 3|A||B|\le \tfrac34|S|^2
 \le \delta(G)|S|\le \sum_{v\in S}d_G(v)=2e(S)+|\partial S|.\qedhere
\]
\end{proof}

The example $K_4$ illustrates a difference between the cut criterion
and the path covering construction of Lu and Zhu~\cite[Definition~8 and
Lemma~9]{LZ22}. The preceding proof gives $Q_{K_4}\in\W_{0,2}(K_4)$.
Suppose that for each edge we could join its ends by an even path
with each edge used at most twice in all six paths. The paths have
total length at least twelve, so every edge is used exactly twice.
Adding the original edge to each path would give six cycles covering
every edge three times. Their union, with multiplicities,
would have degree nine at each vertex, whereas each cycle contributes
even degree.

The degree bound $3n/4$ is sharp for guaranteeing~\eqref{eq:uniform}
with $a=0$ and $b=2$.
For $r\ge1$, let $A$ and $B$ each induce two disjoint $r$-cliques
and add all edges between $A$ and $B$. Then $\delta(G)=3r-1=3n/4-1$, but
$3e(A,B)=12r^2>2m=4r(3r-1)$. This does not rule out absolute
$(1,4)$-choosability.

\begin{proof}[Proof of Proposition~\ref{prop:15}]
We may assume that $G$ has at least one edge. Fix the prescribed
vertex weights $z_v$ and put $Y_v=\sum_{e\ni v}y_e$. As a polynomial in the
edge variables, $F_G(z+Y)$ has homogeneous part of degree $2m$ given by
\[
 \prod_{u\to v}(Y_u-Y_v)(Y_u+Y_v).
\]
For $e=uv$, the variable $y_e$ cancels in $Y_u-Y_v$ and has
coefficient two in $Y_u+Y_v$. The variable of any edge adjacent to
$e$ occurs in both forms, since $G$ is simple. As $G$ has no
isolated edge, each difference has at least one such term.
Thus all $2m$ forms are nonzero.

We apply the weighted permanent theorem of Wu and Yang~\cite[Theorem~1.2]{WY26}
with exponent one for each form and capacity four for each variable.
Choose any $k$ of the $2m$ forms, counting multiplicities, and let $N$
be the number of distinct variables that occur in them. It suffices
to prove that $4N\ge 2k-1$.

Let $T$ consist of the edges that contribute at least one chosen form,
and let $U$ consist of those $e\in T$ for which $y_e$ occurs in none
of the chosen forms.
An edge in $U$ contributes only its difference form and meets no other
edge of $T$, since either form of a neighbouring edge contains $y_e$.
Thus $U$ is a matching. For each $e\in U$, choose an edge $f$ adjacent
to $e$. Then $f\notin T$ and $y_f$ occurs in the difference form for $e$.
Since $f$ has only two ends, it can be chosen for at most two edges of $U$.

Put $t=|U|$ and $h=|T\setminus U|$. Each edge in $T\setminus U$
contributes at most two forms. The $h$ variables indexed by these
edges all occur, together with at least $t/2$ variables from outside $T$.
It follows that
\[
 k\le 2h+t,\qquad N\ge h+t/2,\qquad 4N\ge 2k.
\]
The theorem gives a monomial of degree $2m$ with nonzero coefficient
and all exponents at most four. Its coefficient is unchanged by the
terms of lower degree in $F_G(z+Y)$. The Combinatorial Nullstellensatz
therefore gives a choice from the five-element edge lists for which
$F_G(z+Y)\ne0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:signed}]
Fix the signature $\varepsilon$. Give each vertex the list $\{0\}$
and each edge $e$ the list
$L(e)=\{\varepsilon(e)i:i=1,\ldots,k\}$. For $k=5$ apply
Proposition~\ref{prop:15}. If $\delta(G)\ge 3n/4$, take $k=4$ and apply
Theorem~\ref{thm:14}. For the resulting weighting $w$, put
$\varphi(e)=|w(e)|$. Since $\varepsilon(e)\varphi(e)=w(e)$, we have
$s_{\varepsilon,\varphi}(v)=\sigma_w(v)$ at each vertex $v$.
Hence $\varphi$ is abs-proper for the given signature.
\end{proof}

\section{Two conjectures}\label{sec:conjectures}
Theorem~\ref{thm:23} suggests the following analogue of the $(2,2)$ conjecture.
\begin{conjecture}\label{conj:23}
Every graph is absolutely $(2,3)$-choosable.
\end{conjecture}
Two choices per edge do not suffice. If every vertex and edge of a
triangle has the list $\{-1,1\}$, the only possible values of
$|\sigma_w(v)|$ are $1$ and $3$.

For graphs without isolated edges, Proposition~\ref{prop:15} gives five
choices per edge. We conjecture that the degree assumption in
Theorem~\ref{thm:14} can be dropped.
\begin{conjecture}\label{conj:14}
Every graph without isolated edges is absolutely $(1,4)$-choosable.
\end{conjecture}
Meyer~\cite[Section~3]{Meyer23} and Bensmail et al.~\cite[Conjecture~5.1]{BHMM25}
conjectured that every graph without isolated edges admits a signature
with an abs-proper $2$-labelling. This is Conjecture~\ref{conj:14} with
$L(v)=\{0\}$ and $L(e)=\{-2,-1,1,2\}$ for all $v,e$. Here the signs
of the weights determine the signature and their absolute values give
the labels. In Corollary~\ref{cor:signed} the signature is prescribed. Bensmail et al.~\cite[p.~23]{BHMM25} discuss this
formulation separately from their Conjecture~6.1 on ordinary sums.

An isolated edge with equal prescribed endpoint weights is an obstruction.
Even for a triangle, three choices per edge need not suffice.
Give each vertex weight zero and each edge the list $\{-1,0,1\}$. Distinct adjacent sums force the three edge weights
to be distinct. The sums are then $-1,0,1$ in some order, so two have
equal absolute value.

\section*{Declarations}
\small
\noindent\textbf{Funding.} Kecai Deng is partially supported by the
Natural Science Foundation of Fujian Province (No.~2026J001751),
the Fundamental Research Funds for the Central Universities
(No.~ZQN-904), and the National Natural Science Foundation of China
(No.~11701195).

\smallskip
\noindent\textbf{Conflict of interest.} The author declares no conflict of interest.

\smallskip
\noindent\textbf{Data availability.} No empirical data were used in this theoretical study.

\smallskip
\noindent\textbf{Use of AI.} ChatGPT was used for proof exploration and language editing.
The author takes responsibility for this paper.

\end{document}